\documentclass[11pt]{article}
\usepackage[a4paper,left=26mm,right=26mm,top=23mm,bottom=24mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsfonts,mathtools,amsthm}
\usepackage{txfonts}
\usepackage{booktabs,array,enumitem,microtype,mathrsfs,float,needspace}
\usepackage{fancyhdr}
\newcommand{\runningtitle}{Undecidable covering rates for matroids}
\usepackage[numbers,sort&compress]{natbib}
\usepackage{url}
\usepackage[hidelinks,hypertexnames=false]{hyperref}
\hypersetup{bookmarksnumbered=true,
  pdfauthor={Yangcheng Li},
  pdftitle={Undecidable Covering Rates for Matroids without Exact Multilinear Representations},
  pdfkeywords={matroids, multilinear representations, covering rates, rank error, undecidability}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{remark}

\newtheorem{example}[theorem]{Example}
\usepackage{upquote}
\usepackage{tikz}
\AddToHook{env/thebibliography/before}{\clearpage}
\DeclareMathOperator{\rk}{rank}
\setlist{itemsep=2pt,topsep=4pt}
\allowdisplaybreaks[2]
\begin{document}
\title{Undecidable Covering Rates for Matroids\\ without Exact Multilinear Representations}
\author{Yangcheng Li\thanks{Email: \texttt{liyc@m.scnu.edu.cn}.}\\[3pt]
\small School of Mathematical Sciences, South China Normal University\\
\small Guangzhou 510631, Guangdong, China}
\date{}
\maketitle
\begin{abstract}
An upward approximation of a matroid at resolution $m$ assigns $m$-dimensional subspaces to its elements, preserving total rank and never decreasing any subset rank after normalization by $m$. We measure error in absolute dimensions. On $t$ copies a single approximation must answer $j$ subset queries, with excess at most $bt$ on each query. We ask how many approximations suffice to cover all such lists. For every infinite field, fixed $j\ge1$ and positive rational $b$, it is undecidable whether a bounded number suffice or exponentially many are required, even when all inputs have empty exact dimension spectrum and a supplied uniform bound on absolute error. The result holds for every fixed infinite set of resolutions, both for individual choices and for one common choice. Both exponential rates exist and neither admits uniform approximation to any prescribed positive rational accuracy. The key construction preserves the exact dimensions of a marked group presentation while producing a rank-three matroid with several witnesses whose unit errors occur on disjoint sets of triples.
\end{abstract}


\section{A covering problem with a positive error budget}

Suppose every resolution of a matroid admits an approximation with at most one extra dimension on any subset, but no resolution is exact. At a budget of one dimension per copy, one approximation then suffices on any number of copies. What happens if the budget drops to half a dimension per copy? Even at length one different approximations may now be needed to answer different tests. The issue is whether the number needed stays bounded as the length grows.

We prove an undecidability result for every positive rational budget. All inputs have a uniform bound on absolute error, possibly larger than one, and this bound is supplied. Even so, no algorithm can distinguish bounded covering cost from exponential growth under a promise that one of these alternatives holds. The proof below one dimension per copy exploits the freedom to move the errors between triples.

\subsection{Witnesses, tests and widths}
Let $M$ be a nonempty finite simple matroid on $E$ with rank function $\rho$ and total rank $r$. Throughout, $K$ is an infinite field and logarithms are natural. A \emph{resolution} is a positive integer $m$. An \emph{upward witness} assigns to each $e\in E$ a subspace $U_e\subseteq K^{mr}$ of dimension at most $m$. Its rank function $h$ must satisfy
\[
 h(X)=\dim\sum_{e\in X}U_e\ \ge\ m\rho(X)\quad(X\subseteq E),
 \qquad h(E)=mr.
\]
Thus each singleton has rank $m$. We often identify the witness with $h$. Define the absolute excess, the least worst-case excess and the exact spectrum by
\[
 e_h(X)=h(X)-m\rho(X),\qquad
 A_m(M)=\min_h\max_{X\subseteq E} e_h(X),\qquad
 \mathcal S_K(M)=\{m:A_m(M)=0\}.
\]
These minima exist. A Vandermonde matrix gives a scalar representation of the uniform rank-$r$ matroid on $E$, and $m$ independent copies give an upward witness. Only finitely many integer tables occur at fixed $m$. Say that $M$ has \emph{zero distance} if
\begin{equation}\label{eq:distance}
               \inf_{m\ge1} A_m(M)/m=0 .
\end{equation}
In particular $\rho$ then belongs to the closure of the cone generated by linear ranks over $K$, with its prescribed singleton and total ranks. A uniform bound $A_m(M)\le C_M$ for all $m$ implies \eqref{eq:distance}.

Fix an order $j\ge1$ and a nonempty set $\mathcal M\subseteq\mathbb Z_{>0}$ of allowed resolutions, called a menu. At length $t$ a witness is for $M^{\oplus t}$, whose rank is the sum of the ranks on the copies. Its subspaces can mix different copies. A test word belongs to $A^t$ with $A=(2^E)^j$. Column $k$ lists the $j$ subsets of the $k$th copy. The word determines $j$ subsets $X_1,\dots,X_j$ of the entire direct sum by taking row unions. Empty and repeated rows are allowed. A witness covers the word at budget $b$ if
\[
                     e_h(X_i)\le bt\qquad(1\le i\le j).
\]
The same witness must serve all rows. Each row has its own allowance, independent of $m$. For example, with $j=2$, $b=1$ and $t=3$, an excess pair $(3,3)$ passes while $(4,0)$ fails.

A fractional cover is a finite weighted family of witnesses with nonnegative weights, such that the sum of the weights covering each word is at least one. Minimize total weight. Write $W_m(t,b)$ for the optimum at fixed resolution, using infinity if no cover exists. The \emph{variable} width $W_v(t,b)$ lets each witness use any $m\in\mathcal M$. The \emph{common} width is $W_c(t,b)=\inf_{m\in\mathcal M}W_m(t,b)$. The common choice is made separately at each length. For integral covers all weights must be integers. Our quantities of interest are
\begin{equation}\label{eq:rates}
 R_v(b)=\lim_{t\to\infty}\frac{\log W_v(t,b)}{t},
 \qquad R_c(b)=\lim_{t\to\infty}\frac{\log W_c(t,b)}{t}.
\end{equation}
Theorem~\ref{thm:rates} proves existence at every positive budget under \eqref{eq:distance}. We always have $R_v\le R_c$ when both limits exist.

\subsection{Main results}
\begin{theorem}[A gap with no exact dimensions]\label{thm:main}
Fix an infinite field $K$, an integer $j\ge1$, a rational $b>0$ and any infinite menu $\mathcal M$. Put
\[
        k=k(j,b)=\begin{cases}
             1 & b\ge1,\\
             \lceil j/b\rceil & 0<b<1 .
        \end{cases}
\]
The input consists of the rank table of a finite simple matroid $N$ and an integer $C_N$ with the promise
\begin{equation}\label{eq:promise}
                    1\le A_m(N)\le C_N\qquad(m\ge1).
\end{equation}
For every fixed positive rational $a$, it is undecidable which of the following two cases holds, even with the additional promise that one of them holds.
\begin{enumerate}[label=\textup{(\roman*)}]
\item There is an allowed resolution $m$ such that at every length $t\ge1$ an integral cover of size at most $k$ exists at resolution $m$.
\item At every length $t\ge1$ one has $W_c(t,b)\ge W_v(t,b)>k\exp(3at)$.
\end{enumerate}
The same reduction works for all infinite menus. For any infinite menu of odd resolutions a second reduction also ensures $A_2(N)=1$.
\end{theorem}

\begin{corollary}\label{cor:main}
Fix $K,j,b,\mathcal M$ as in Theorem~\ref{thm:main}. On inputs satisfying \eqref{eq:promise}, both rates exist, are finite and agree with their respective integral-cover rates. For either model it is undecidable whether the rate is zero. No uniform algorithm approximates the rate to any fixed positive rational absolute tolerance, or returns a nonempty finite subset of the menu whose rate is within that tolerance of the full menu rate. Such finite subsets always exist. All assertions persist on infinite menus of odd resolutions with $A_2(N)=1$.
\end{corollary}

The decision problems refer to ordinary algorithms on finite data, with $K$ and the menu fixed. The input rank and $C_N$ may grow. We make no claim of equality between $R_v$ and $R_c$. Some short lengths may have infinite width. At $0<b<1$ the promise precludes one witness covering every test at length one, since every excess is integral. At $b=0$ both widths have an exponential lower bound throughout the promised class (Corollary~\ref{cor:zero}).

\paragraph{Relation to earlier work.}
For scalar rank covers, the covering width and the role of mixed witnesses were studied in \cite{four}. Multilinear representations replace scalar columns by equal-dimensional subspaces \cite{pvz61}. K\"uhne and Yashfe proved undecidability results for exact and almost multilinear representability \cite{kuhneyashfe36,ky49}. The dimension spectrum and the difficulty of computing its eventual period were studied in \cite{period}. Every output in our reduction is almost multilinearly representable and has no exact multilinear representation. We ask for the cost of covering tests with positive absolute error, allowing arbitrary mixing across copies.

Our intermediate result also addresses approximation at a single resolution. The trace obstruction for the Weyl matroid \cite[Section~5.2]{kpy65} excludes exact representations in characteristic zero. In Section~\ref{sec:completion} we construct a fixed rank-three example with no exact dimension and with $A_m=1$ for every $m$ over every infinite field. We use the group encoding and the dimension test of \cite[Sections~2 and~5]{period}. The additional step is to distribute a bounded defect across several lines, with different lines available to different witnesses of the same matroid. This works even when the marked spectrum is empty.

\paragraph{Proof plan.}
Section~\ref{sec:rates} proves the limit formulas. Section~\ref{sec:binomial} gives a single probability law that bounds how much of the test set any witness can cover. Sections~\ref{sec:transport} and~\ref{sec:completion} construct rank-three matroids. One carries the undecidable choice and another rules out exactness with errors that can be moved. Section~\ref{sec:gap} combines them and separates the rate question from exact selection of resolutions for a single copy (Corollary~\ref{cor:exactmenu}).

\section{Covering rates at positive absolute budgets}\label{sec:rates}

Fix $j\ge 1$, write $s=|A|$, and use natural logarithms. The main issue with an infinite menu is that a witness chosen at one length may have arbitrarily high resolution. We first show how to extend that witness to longer words while keeping its resolution fixed.

\begin{lemma}\label{lem:tails}
Suppose $M$ has zero distance. For every fixed integer $m\ge 1$ and every $a>0$, each word of every sufficiently large length $u$ has a resolution-$m$ witness with excess at most $au$ in each row.
\end{lemma}

\begin{proof}
By zero distance there are a positive integer $q$ and subspaces $U_e$ with total span of dimension $qr$ such that
\[
 q\rho(S)\le \dim\sum_{e\in S}U_e
           \le q\rho(S)+\frac{aq}{2m}
 \qquad(S\subseteq E).
\]
We will use a block of $q$ identical columns. Choose one vector $v_{e,i}\in U_e$ for each label $e$ and copy $1\le i\le q$. We claim that these vectors can preserve independence on every union of bases $B_i$ of the respective copies.

For a fixed choice of bases, any subcollection of their slots with underlying label set $S$ has size at most $q\rho(S)$, since it uses at most $\rho(S)$ slots in each copy. Thus the sum of the corresponding subspaces has dimension at least the number of slots. This is the criterion for independent representatives of Rado~\cite{rado}. We recall its proof. Induct on the number of slots. The cases of zero or one are immediate. If a nonempty proper subcollection has equality, select its vectors first and pass to the quotient by their span. The condition there follows by adjoining the selected slots to each remaining subcollection. Otherwise choose any nonzero vector in the first slot and quotient by its line. All nonempty remaining subcollections had at least one dimension to spare. In either case lift the independent vectors obtained by induction.

Consequently the determinant for each union of bases is a nonzero polynomial in the vector coordinates relative to fixed bases of the $U_e$. Their finite product has a nonzero value over the infinite field $K$. The resulting vectors give a scalar witness on the entire block. Indeed, independent sets chosen separately in each copy extend to such a union of bases, so domination holds on every subset, and the total rank is $qr$. A row repeating $S$ has rank at most $\dim\sum_{e\in S}U_e$. Taking $m$ independent copies of the vector arrangement at the same labels gives a resolution-$m$ witness with row excess at most $aq/2$.

Group equal columns of the word into blocks of length $q$, leaving at most $s(q-1)$ individual columns. On each leftover column take $m$ independent copies of a scalar representation of the uniform rank-$r$ matroid, available by the Vandermonde construction. Its excess is at most $mr$. Direct sums on disjoint blocks add the excesses, and permuting the copies back gives the bound
\[
 au/2+mr s(q-1)\le au
\]
for all sufficiently large $u$.
\end{proof}

For a probability law $P$ on $A$ with integer counts $tP(x)$, let $T_t(P)$ consist of the words with those counts. For $\alpha=m$ or $\alpha=v$, write $C_{\alpha,t}(P,b)$ for the fractional width restricted to $T_t(P)$ and put
\[
 c_{\alpha,t}(P,b)=t^{-1}\log C_{\alpha,t}(P,b).
\]
For each law $P$ choose types $P^{(t)}\to P$ with support contained in $\operatorname{supp}P$, for instance by rounding counts down and distributing the remainder among positive entries.

\begin{theorem}[Rates for fixed, variable and common resolutions]\label{thm:rates}
Suppose $M$ has zero distance, $b>0$, and $\mathcal M$ is any nonempty menu. For $m\in\mathcal M$ and for the variable model, the limits
\[
 r_\alpha(P,b)=\lim_{t\to\infty} c_{\alpha,t}(P^{(t)},b)
\]
exist independently of the supported rounding and are upper semicontinuous in $P$. Moreover $r_v(P,b)=\inf_{m\in\mathcal M}r_m(P,b)$. The full covering rates exist as limits in $[0,\log s]$ and satisfy
\begin{align*}
 R_m(b)&=\lim_{t\to\infty}t^{-1}\log W_m(t,b)=\max_P r_m(P,b),\\
 R_v(b)&=\max_P\inf_{m\in\mathcal M}r_m(P,b),\\
 R_c(b)&=\inf_{m\in\mathcal M}\max_P r_m(P,b).
\end{align*}
Integral covers give the same rates. For every $\varepsilon>0$, some finite nonempty subset of $\mathcal M$ increases each of $R_v(b)$ and $R_c(b)$ by at most $\varepsilon$.
\end{theorem}

\begin{proof}
Suppress $b$ in the proof. For a fixed resolution or the variable model, the fractional width on a type class is the reciprocal of the largest fraction covered by a single witness. Summing the covering constraints proves the lower bound, and averaging a maximizing witness over all permutations of copies achieves it after rescaling. The maximum exists because coverage is a subset of a finite set. Permuting copies acts transitively on the class and preserves admissibility, so the average success probability is constant there. Thus $C_{v,t}(P)=\min_{m\in\mathcal M} C_{m,t}(P)$, with the value infinity for zero coverage. Restricting a cover and combining covers give
\[
 \max_P C_{\alpha,t}(P)\le W_\alpha(t)
 \le (t+1)^s \max_P C_{\alpha,t}(P),
\]
where the maxima are over length-$t$ types. Lemma~\ref{lem:tails} gives eventual finiteness and $0\le c_{\alpha,t}\le\log s$ for each fixed model.

\paragraph{Extending a type class cover.}
Let $Q$ be a length-$k$ type with finite cost at resolution $m$. Suppose $0<\theta<1$ and $\theta Q(x)<P(x)$ whenever $Q(x)>0$. For any sequence of types $Q_t\to P$, the counts of $\ell=\lfloor\theta t/k\rfloor$ copies of $Q$ fit inside $tQ_t$ for all large $t$. Use $\ell$ copies of a maximizing witness for $Q$. The remaining counts specify a word of length $u=t-\ell k\to\infty$ in any chosen order. By Lemma~\ref{lem:tails} with $a=b$, this word can be covered at the same resolution. The direct sum covers at least
\[
 \left(|T_k(Q)|/C_{m,k}(Q)\right)^\ell
\]
words of type $Q_t$, since the choices in different blocks are independent. Writing $H(P)=-\sum_{x:P(x)>0}P(x)\log P(x)$, we obtain
\begin{equation}\label{eq:ratepad}
 \limsup_{t\to\infty} c_{m,t}(Q_t)
 \le \theta c_{m,k}(Q)+H(P)-\theta H(Q)
                 +\frac{\theta s\log(k+1)}{k}.
\end{equation}
Here we used the multinomial bounds
$(k+1)^{-s}\exp(kH(Q))\le |T_k(Q)|\le\exp(kH(Q))$.
Indeed, under $Q^{\otimes k}$ the counts $kQ$ are most probable. Among count vectors of positive probability, moving one count from a surplus to a deficit increases the probability. Each word of the maximizing type has probability $\exp(-kH(Q))$, and there are at most $(k+1)^s$ types. The same inequality~\eqref{eq:ratepad} holds with $v$ on both sides by fixing a maximizing resolution for the length-$k$ type before extending it.

\paragraph{Passage to limits.}
Take $Q=P^{(k)}$. For $k\ge2$ put
\[
 \theta_k=(1-1/k)\min\left\{1,\min_{x:P^{(k)}(x)>0}\frac{P(x)}{P^{(k)}(x)}\right\}.
\]
The support condition ensures that $\theta_k>0$ and $\theta_k\to1$. First let $t\to\infty$ for each fixed $k$ and its chosen resolution. Only then let $k$ increase. This order avoids needing a uniform tail length in Lemma~\ref{lem:tails}. Along a subsequence realizing the lower limit of the rounded costs, the entropy difference and the last term in~\eqref{eq:ratepad} tend to zero. Hence
\[
 \limsup_{t\to\infty}c_{\alpha,t}(Q_t)
 \le \liminf_{k\to\infty}c_{\alpha,k}(P^{(k)})
 \qquad\text{whenever }Q_t\to P .
\]
Taking the rounded types on the left proves existence. Interchanging two supported roundings proves independence. The bound also holds along subsequences of lengths. It implies upper semicontinuity by a diagonal choice. Given $P_i\to P$, choose increasing lengths $t_i$ with a rounded type within $1/i$ of $P_i$ and its cost within $1/i$ of $r_\alpha(P_i)$. These types converge to $P$, so $\limsup_i r_\alpha(P_i)\le r_\alpha(P)$.

Clearly $r_v(P)\le\inf_m r_m(P)$. For all sufficiently large $k$ choose $m_k$ attaining the variable optimum for $P^{(k)}$. At this fixed resolution~\eqref{eq:ratepad} gives
\[
 \inf_m r_m(P)\le r_{m_k}(P)
 \le \theta_k c_{v,k}(P^{(k)})+H(P)-\theta_k H(P^{(k)})
              +\frac{\theta_k s\log(k+1)}{k}.
\]
Letting $k$ grow proves equality. For each of the fixed and variable models, restricting to rounded types gives the lower rate bound $\max_P r_\alpha(P)$, attained by compactness. For the upper bound, take maximizing types along a subsequence realizing the upper rate limit and extract a convergent subsequence. The preceding upper limit bound and the polynomial number of types give the claimed maximum.

\paragraph{Common resolution and integral covers.}
At fixed $m$, concatenating fractional covers of length $k$ with product weights gives $W_m(\ell k)\le W_m(k)^\ell$. The fixed-resolution limit thus gives $R_m\le k^{-1}\log W_m(k)$ for every $k$, including infinite costs. Taking the infimum over $m$ bounds $k^{-1}\log W_c(k)$ below by $\inf_m R_m$. The matching upper limit follows from $W_c(k)\le W_m(k)$ for each fixed $m$.

At a given length only finitely many coverage patterns and hence finitely many families of such patterns are possible. Thus every finite fractional optimum $W$ is attained, even when optimizing over common resolutions. Sample $\lceil W(1+t\log s)\rceil$ witnesses independently from the normalized weights. Each word is missed with probability at most $\exp(-1-t\log s)$, so some sample covers all words. This preserves a prescribed or common resolution and changes the normalized logarithm by $o(1)$.

Finally the open sets $\{P:r_m(P)<R_v+\varepsilon\}$ cover the probability simplex. A finite subcover gives the desired approximation for $R_v$ by its formula. Adjoin one resolution with $R_m<R_c+\varepsilon$ to approximate $R_c$ as well.
\end{proof}

\section{A test distribution uniform in the resolution}\label{sec:binomial}

If $M$ has no exact representation at resolution $m$, each witness on one
copy has positive integral excess on some subset. On several copies a
witness may mix the copies, so these individual errors need not add.
We compare the excess to a binomial variable by contracting a basis in
one copy at a time. The distribution of tests will depend only on $M$.

Let $\mathcal B$ be the bases and $\mathcal F$ the proper flats of $M$. A flat is a subset that gains rank upon adding any outside element. For each $X\in\mathcal F$, extend a basis of $X$ to a basis $B_X$ of $M$. Form an indexed list $(X_i,B_i)_{0\le i<D}$ consisting of every $(X,B_X)$ for $X\in\mathcal F$ and every $(E,B)$ for $B\in\mathcal B$. Use index zero for one entry of the form $(E,B)$. Put
\[
      D=|\mathcal F|+|\mathcal B|,\qquad p=1/D .
\]
Let $\mu$ be the law of $X_i$ for a uniform index. Thus $E$ has mass $|\mathcal B|/D$ and each proper flat has mass $1/D$. Both $D$ and $\mu$ are computable from the rank table. For a simple rank-three matroid on $n$ elements,
\begin{equation}\label{eq:flatcount}
      D\le 1+n+\binom n2+\binom n3 ,
\end{equation}
since every line is the closure of a pair. This keeps the later number of summands polynomial in $n$ for fixed parameters.

\Needspace{12\baselineskip}
\begin{theorem}[Binomial comparison at nonexact resolutions]\label{thm:binomial}
Suppose $M$ has no exact representation over $K$ at resolution $m$.
Put $a_m=A_m(M)\ge1$. For any resolution-$m$ witness $h$ on $M^{\oplus t}$, draw one independent
test of law $\mu$ in each copy and let $Z_h$ be the absolute excess of
$h$ on their union. If $Y_t\sim\operatorname{Bin}(t,p)$, then every
nonincreasing convex function $\phi\colon[0,\infty)\to\mathbb R$ satisfies
\begin{equation}\label{eq:convex-binomial}
    \mathbb E\phi(Z_h)\le \mathbb E\phi(a_mY_t).
\end{equation}
In particular, for $0\le s<p$,
\begin{equation}\label{eq:tail-binomial}
    \Pr\{Z_h\le a_m st\}\le \exp\bigl(-2t(p-s)^2\bigr).
\end{equation}
\end{theorem}

\begin{proof}
Write $R=M^{\oplus(t-1)}$ for the remaining copies, with rank function
$\rho_R$ and ground set $F$. For each basis $B$ of the first copy,
quotient by the span of its subspaces and retain only the labels in $F$.
The resulting rank function is
\[
      h_B(T)=h(B\cup T)-mr,\qquad T\subseteq F,
\]
since domination and the singleton bounds give $h(B)=mr$.
This is a witness on $R$. Indeed, domination on $B\cup T$ gives
$h_B(T)\ge m\rho_R(T)$, the total rank bound gives equality for $T=F$,
and taking a quotient preserves the singleton bounds.

Fix $T\subseteq F$ for the moment. For each list entry define
\[
   x_i=e_h(X_i\cup T),\qquad y_i=e_{h_{B_i}}(T),\qquad
   \delta_i=x_i-y_i .
\]
The conditional rank $q(X)=h(X\cup T)-h(T)$ is represented by
quotienting by the span of $T$. It need not dominate $m\rho$.
Nevertheless, $|B_i\setminus X_i|=r-\rho(X_i)$ and the singleton bounds
give
\[
  \delta_i=q(X_i)-q(B_i)+m\bigl(r-\rho(X_i)\bigr)\ge0 .
\]
Also $y_i\le x_0$ for every $i$, by $B_i\subseteq E=X_0$ and
$\rho(B_i)=\rho(E)$.

We claim that
\begin{equation}\label{eq:pay}
                         \sum_i\delta_i\ge a_m .
\end{equation}
The empty flat is in the list since $M$ is simple. If all gaps vanished, its entry would give $q(B_{\varnothing})=mr$ and the entries $(E,B)$ would force $q(B)=q(E)=mr$ for every basis. The flat entries would then give $q(X)=m\rho(X)$ on all flats. For any other subset, a basis of that subset gives the lower bound by extension to a full basis, and its closure gives the matching upper bound. This already proves the unit bound.

For the quantitative bound choose a basis $B_*$ minimizing $q(B)$ and put $c=mr-q(B_*)$. Represent $q$ by blocks of $m$ columns, padding with zero columns if necessary. Append $c$ generic rows. Every basis block of $mr$ columns now has full column rank, since for each basis the row space lacked at most $c$ dimensions. Project generically to $mr$ rows preserving these finitely many basis ranks. Both choices work simultaneously over $K$ by nonvanishing of finitely many minors. Every independent set extends to a basis, so the new ranks dominate $m\rho$ and the total rank is $mr$. We have obtained a witness $q'$ with $q'(X)\le q(X)+c$ for every $X$.

Take a proper flat $X$ where the excess of $q'$ is maximal. Indeed, passage to the closure preserves target rank and cannot decrease represented rank. The maximum is at least $a_m>0$, whereas the excess on $E$ is zero. Then
\[
 a_m\le q(X)+c-m\rho(X)
     =\delta_{X,B_X}+q(B_X)-q(B_*)
     \le\delta_{X,B_X}+\delta_{E,B_*}.
\]
The subscripts indicate the proper flat entry and the separate full-set entry for $B_*$. This proves \eqref{eq:pay}.

\paragraph{Moving the shift to a fixed entry.}
The gaps depend on $T$. To apply induction, we need the same distinguished index for every $T$. We show that
\begin{equation}\label{eq:fixed-binomial}
       \sum_{i=0}^{D-1}\phi(x_i)
          \le \phi(y_0+a_m)+\sum_{i=1}^{D-1}\phi(y_i).
\end{equation}
For each $i>0$ the decrease $\phi(y_i)-\phi(x_i)$ is at least the decrease on an interval of length $\delta_i$ starting anywhere to the right of $y_i$, by convexity. Place these intervals consecutively starting at $x_0$, which dominates all the $y_i$. Prepend the interval from $y_0$ to $x_0$. The decreases on the resulting adjacent intervals telescope to $\phi(y_0)-\phi(y_0+\sum_i\delta_i)$, at least $\phi(y_0)-\phi(y_0+a_m)$ by \eqref{eq:pay} and monotonicity. This gives \eqref{eq:fixed-binomial}.

Average \eqref{eq:fixed-binomial} over the independent tests in $R$ and
divide by $D$. Each contracted witness $h_{B_i}$ was fixed before
drawing these tests. Induction on $t$, starting with zero excess for
zero copies, bounds the resulting right side by
\[
     p\,\mathbb E\phi(a_m Y_{t-1}+a_m)+(1-p)\mathbb E\phi(a_m Y_{t-1})
        =\mathbb E\phi(a_mY_t).
\]
This proves \eqref{eq:convex-binomial}, since the translated function
$z\mapsto\phi(z+a_m)$ also satisfies the hypotheses.

For $\lambda>0$ apply Markov's inequality and
\eqref{eq:convex-binomial} with $\phi(z)=e^{-\lambda z/a_m}$ to obtain
\[
  \Pr\{Z_h\le a_m st\}\le
    \exp\{t(\lambda s+g(\lambda))\},\qquad
    g(\lambda)=\log(1-p+pe^{-\lambda}).
\]
We have $g(0)=0$, $g'(0)=-p$, and
$g''(\lambda)=v(1-v)\le1/4$ for
$v=pe^{-\lambda}/(1-p+pe^{-\lambda})$. Hence
$g(\lambda)\le-p\lambda+\lambda^2/8$.
Taking $\lambda=4(p-s)$ proves \eqref{eq:tail-binomial}.
\end{proof}

\begin{corollary}[Amplification by direct sums]\label{cor:amplification}
Let $W$ be any simple matroid and let $N=W\oplus M^{\oplus u}$.
Suppose every resolution in the allowed menu is nonexact for $M$.
For $b\ge0$ and an integer $u\ge1$ with $u\ge2bD$, the widths of $N$
at every order $j\ge1$ and length $t\ge1$ satisfy
\begin{equation}\label{eq:amplification}
     W_c(t,b)\ge W_v(t,b)\ge \exp\!\left(\frac{ut}{2D^2}\right).
\end{equation}
\end{corollary}

\begin{proof}
Choose empty tests in the $W$ copies and independent $\mu$-tests in
the $ut$ copies of $M$. Repeat this one row in all $j$ positions.
Given any witness on $N^{\oplus t}$, contract a fixed basis of
$W^{\oplus t}$ and retain only the copies of $M$. The basis argument
in Theorem~\ref{thm:binomial} gives a witness of the same resolution on
$M^{\oplus ut}$. For every sampled row the target rank is unchanged
and quotienting can only decrease the represented rank. Thus success
of the original witness implies excess at most $bt$ after contraction.
By \eqref{eq:tail-binomial} with $s=b/(u a_m)\le p/2$, each allowed witness
has success probability at most $\exp(-utp^2/2)$.

For a fractional cover with weights $w_h$, averaging its covering
inequalities against this single law gives
\[
     1\le \sum_h w_h\,\Pr\{h\text{ succeeds}\}
       \le \exp(-utp^2/2)\sum_h w_h .
\]
This holds even when the resolutions vary across the cover. Restricting
to a common resolution can only increase the infimum.
\end{proof}

\begin{corollary}[Zero budget]\label{cor:zero}
If $M$ has no exact dimension in the menu, then at every order $j\ge1$ and every $t\ge1$,
\[
              W_c(t,0)\ge W_v(t,0)\ge (1-1/D)^{-t}.
\]
\end{corollary}
\begin{proof}
Apply Theorem~\ref{thm:binomial} with $\phi(z)=\max(0,1-z)$. Since $Z_h$ and $a_mY_t$ are nonnegative integers and $a_m\ge1$, the success probability on one random row is at most $\Pr(Y_t=0)=(1-1/D)^t$. Repeat the row in all positions and average the covering constraints as above. The bound includes the case of infeasibility and does not assume a limit at zero.
\end{proof}

\section{Putting a bounded defect on separate lines}\label{sec:transport}

We use a version of the colored presentation construction of \cite[Theorem~2.2]{period}. We give the details because the distribution of errors inside each disc matters. For an invertible matrix $T$ put
\[
             d(T)=\rk(T-I),\qquad \nu(T)=\dim\ker(T-I).
\]
The two quantities enter with opposite roles. A relator requires $d=0$, whereas a marked word requires $\nu=0$.

The first assertion below is the reflection length formula for the general linear group \cite[Proposition~2.16]{hlr}. We include its short proof and the form needed for marked words.

\begin{lemma}[Splitting a matrix defect]\label{lem:factors}
An invertible matrix $T$ is a product of $d(T)$ invertible matrices $S$ with $d(S)=1$. It can also be written $T=VS_k\cdots S_1$, where $k=\nu(T)$, $\nu(V)=0$ and each $d(S_i)=1$.
\end{lemma}
\begin{proof}
If $T\ne I$, put $F=\ker(T-I)$ and choose $x\notin F$. Then $Tx\notin F$. Choose a functional $\ell$ vanishing on $F$ with $\ell(x)=1$ and $\ell(Tx)\ne0$. Indeed the two nonzero images modulo $F$ are either proportional or independent. The matrix $S=I+(Tx-x)\ell$ has determinant $\ell(Tx)\ne0$ and $S^{-1}T$ fixes $F+Kx$. Its defect is exactly $d(T)-1$, since $d(ST')\le d(S)+d(T')$ for invertible $S,T'$. Induction proves the first assertion.

For the second, choose $D$ of rank $k$ mapping $\ker(T-I)$ isomorphically onto a complement of $\operatorname{im}(T-I)$ and vanishing on a chosen complement of the kernel. For every nonzero $\alpha$, the matrix $T-I+\alpha D$ is invertible. Choose $\alpha\ne0$ with $V=T+\alpha D$ also invertible, possible since $\det T\ne0$ and $K$ is infinite. Apply the first assertion to $V^{-1}T$, whose defect is $k$.
\end{proof}

For a finite presentation $G=\langle g_1,\dots,g_n\mid R_1,\dots,R_s\rangle$ and a nonempty finite list of marks $\mathbf w=(w_1,\dots,w_h)$ define
\[
 \Sigma_K(G,\mathbf w)=
 \{m\ge1:\ \exists\,\pi:G\to\mathrm{GL}_m(K)
       \text{ a homomorphism with }\nu(\pi(w_i))=0\ \text{for all }i\}.
\]
An arbitrary invertible assignment to the generators evaluates each word $v$ to $T_v$ and need not be a homomorphism from $G$.

\begin{proposition}[Conversion with unit excess]\label{prop:disc}
Given $G,\mathbf w$ and positive integers $L,k$, one can effectively construct a simple rank-three matroid $D_0$ with $\mathcal S_K(D_0)=\Sigma_K(G,\mathbf w)$ over every infinite field. In any dimension $m$ in which an invertible assignment satisfies
\begin{equation}\label{eq:capacity}
        d(T_{R_i})\le L\quad\text{for all relators},\qquad
        \nu(T_{w_i})\le L\quad\text{for all marks},
\end{equation}
there are $k$ witnesses $h_1,\ldots,h_k$ on this same matroid, all at resolution $m$, such that
\begin{equation}\label{eq:disjoint}
              \sum_{\ell=1}^k e_{h_\ell}(X)\le1
                         \qquad(X\subseteq E(D_0)).
\end{equation}
In particular $A_m(D_0)\le1$. For fixed $L,k$ the number of elements is at most linear in the presentation and mark lengths, counting generators and one symbol per word.
\end{proposition}

\begin{proof}
\emph{The complex.}
Use a bouquet of three-edge circles, one per generator with its own two nonbase vertices. If necessary include a dummy generator with a relation killing it, and give it the identity matrix. Trace each word as a closed edge path, traversing letters from right to left so that successive linear maps compose in the order of matrix multiplication. Append cancelling pairs of letters as needed to give each path length at least $kL+2$, without changing its evaluation. The word paths may repeat vertices or edges. For each path $v_0,v_1,\dots,v_\ell=v_0$ add a separate circle of new vertices $a_0,\dots,a_{\ell-1}$ and the faces
\[
        \{a_i,a_{i+1},v_{i+1}\},\qquad
        \{a_i,v_i,v_{i+1}\}\qquad (i\bmod\ell).
\]
This is the mapping cylinder of the path. All identifications of bottom edges occur in the original graph. Each $a_i$ joins just $v_i$ and $v_{i+1}$ on the bottom. These vertices are distinct, so even immediate backtracking causes no identification of a diagonal with a vertical edge. Cap every top circle, including every marked one, by a cone with a fresh vertex.

Subdivide barycentrically. The new vertices are nonempty simplices of the old complex, colored by dimension plus one. The graph joins comparable simplices. Each three-clique is a chain and bounds a triangular face. In each marked cap choose one small triangle lying entirely in its interior, for example the chain consisting of the cone vertex, a radial edge and a cap face incident to it. Remove the open small triangle, retaining its three edges. Thus the only three-cliques without a face are precisely the prescribed holes. Fix the hole in the last coarse face of the cap, using the traversal order of its word. The number of simplices changes by a bounded factor under subdivision, proving the size claim.

\emph{The rank table.}
Take three frame labels $b_1,b_2,b_3$ and one label for each edge of the colored graph. For each pair $i,j$ of colors put the two corresponding frame labels and all edges between those colors on one line, called a side. The three edges of each filled triangle form a further line. Any two distinct lines share at most one label, since the graph is simple and a triangle uses each color pair once. Complete with lines of size two on all remaining pairs. The independent sets are the sets of size at most two and the triples off these lines. Indeed any pair can be enlarged from any independent triple since its line cannot contain that entire triple. The frame is a basis. This gives the advertised simple rank-three matroid independently of the field.

\emph{Transports and necessity.}
In an exact representation the frame gives coordinate summands $K^m$ in $K^{3m}$. An oriented edge $a\to b$ between colors $i,j$ must have space
\[
       \{(-x,T_{ab}x): x\in K^m\}
                    \subseteq K^m_i\oplus K^m_j
\]
by the side and pair ranks. The transports are invertible and $T_{ba}=T_{ab}^{-1}$. For any three edges, one on each side, orient them in color order $1\to2\to3\to1$. If their matrices are $T_1,T_2,T_3$, the rank of the three spaces is
\begin{equation}\label{eq:triangle}
                       2m+d(T_3T_2T_1).
\end{equation}
Indeed a dependence is determined by its initial vector, which is fixed by the product. For a graph triangle this product is the transport around its boundary. Filled faces therefore have identity transport, while holes have no nonzero fixed vector.

\emph{Reading the words from the faces.}
Consider consecutive boundary maps $T_i$ and spokes $P_i$ directed from the center to the boundary. Before identifying the last spoke with the first, define $S_i=P_{i+1}^{-1}T_iP_i$. Cancellation gives
\begin{equation}\label{eq:telescope}
 S_{\ell-1}\cdots S_0=P_\ell^{-1}(T_{\ell-1}\cdots T_0)P_0 .
\end{equation}
In a closed fan $P_\ell=P_0$, so the two products are conjugate. A new starting point conjugates a loop product, and reversing orientation inverts it. Both operations preserve $d$ and $\nu$.

First apply \eqref{eq:telescope} to the six small triangles of each old face, composing the two halves of each old edge. Thus every old face has identity boundary product except the face containing a hole in each marked cap, whose product has nullity zero. Apply \eqref{eq:telescope} to each cap. Its boundary product is the identity for a relator and has nullity zero for a mark. If $V_i$ goes from $v_i$ to $a_i$, the two cylinder faces give
\[
                  T_i^{\rm top}=V_{i+1}T_i^{\rm bottom}V_i^{-1}.
\]
The bottom word product is therefore conjugate to the top product. Reading each generator around its original circle yields matrices satisfying every relator and every mark condition, as required.

\emph{Placing the errors.}
Conversely, start with an assignment as in \eqref{eq:capacity}. Place the generator matrix on one oriented edge of each generator circle and identities on the other two. Copy the bottom path transports to the top circle via identity vertical edges, taking the diagonal transports by composition. Every cylinder triangle has identity transport.

Consider a cap with boundary transports $T_0,\dots,T_{\ell-1}$ and product $T=T_{\ell-1}\cdots T_0$. Use Lemma~\ref{lem:factors} to write
\[
                      T=S_{\ell-1}\cdots S_0
\]
with identities filling unused positions. A relator needs at most $L$ ordinary factors of defect one. A mark needs at most $L$ ordinary factors and one final factor $S_{\ell-1}$ with nullity zero. In each cap reserve the last face, then divide the first $kL$ faces into $k$ consecutive blocks of length $L$. To build witness $h_q$, place all ordinary factors, in order, in block $q$ in every cap. Inserting identity factors elsewhere leaves their product unchanged. The exceptional factor for a mark always occupies the last face.

To realize this placement with the given boundary maps, set
\[
 P_0=I,\qquad P_{i+1}=T_iP_i S_i^{-1}.
\]
Equation~\eqref{eq:telescope} gives $T=P_\ell^{-1}T$ since $P_0=I$ and the prescribed factors multiply to $T$. Thus $P_\ell=I$ as required. Each face has transport $S_i$ based at the center.

Split each old edge consistently into two edges with the same product. Each old face is now a fan of six triangles around its barycenter. Use the radial rule again with five identity factors and the entire boundary product on one small triangle. For the exceptional marked face choose this triangle to be the hole. Hence all filled faces have defect at most one and every hole has nullity zero. In the case of an exact group representation we take all relator factors and all ordinary mark factors equal to the identity. Then every filled face has defect zero.

\emph{All remaining subsets.}
Replace $T_{ab}$ by $(s_b/s_a)T_{ab}$ with a nonzero scalar per graph vertex. This preserves products around closed graph paths and the inverse relation on each edge. Two different edges on the same side have distinct scalar monomials in the same orientation. Their transport difference is generically invertible since $\det(zT-T')$ is a nonzero polynomial for invertible $T,T'$ and their monomial ratio $z$ is nonconstant. For a triple with one edge on each side the scalar product around the colors is identically one exactly when the three edges form a graph triangle. Indeed incoming and outgoing vertices must cancel separately at each color. In every other case the same determinant argument makes the product minus the identity invertible. Distinct powers of a nonconstant Laurent monomial remain distinct in every characteristic. After clearing denominators, infinitude of the field permits these finitely many nonvanishings simultaneously, including $s_a\ne0$ for every vertex.

Thus all pairs on a side span the side space. Edges on different sides intersect trivially by projection onto a coordinate present in just one of them. A frame label and an opposite edge are also independent. Whenever two labels share a side, any point off it projects isomorphically onto the missing coordinate. All remaining triples are covered by \eqref{eq:triangle}. In particular every basis has rank $3m$. A set of size at least four either lies on a side or contains a basis. The only possible errors are therefore single units on individual filled three-point lines. Each such line belongs to a unique small triangle and hence to a unique old face. Only ordinary factors can cause these errors, and the blocks for different witnesses are disjoint. This proves \eqref{eq:disjoint}. For a marked representation of $G$ itself no ordinary factor is needed, which proves the converse for the exact spectrum.
\end{proof}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[font=\small,line join=round]
\foreach \shift/\loc/\num in {0/0/1,4.2/60/2,8.4/120/3}{
 \begin{scope}[xshift=\shift cm]
  \fill[black!18] (0,0)--(300:1.32)--(360:1.32)--cycle;
  \fill[teal!62!black] (0,0)--(\loc:1.32)--({\loc+60}:1.32)--cycle;
  \foreach \a in {0,60,...,300}{
   \draw[line width=.5pt] (0,0)--(\a:1.32)--({\a+60}:1.32);
  }
  \node[text=white] at ({\loc+30}:.77) {$S$};
  \node at (330:.77) {$V$};
  \node at (0,-1.57) {Witness $h_{\num}$};
 \end{scope}
}
\end{tikzpicture}
\caption{A marked cap before subdivision, illustrating one ordinary factor $S$ in three possible positions and a last factor $V$ with $\nu(V)=0$. Unlabelled faces have identity product. In each drawing the boundary product is $VS$. The last face contains the same hole after subdivision. The three choices put the error on different faces.}
\label{fig:fan}
\end{figure}

\section{A unit bound at every dimension}\label{sec:completion}

Proposition~\ref{prop:disc} requires an assignment of small defect. To guarantee this at all dimensions, we adjoin one fixed group. Its marked word is trivial in all genuine linear representations, but can have very few fixed vectors if we allow bounded error in the relation. Write $[u,v]=uvu^{-1}v^{-1}$.

The group is the Baumslag--Solitar group $\mathrm{BS}(2,3)$ \cite{bs}. Its finite-quotient obstruction and approximations in Frobenius norm are discussed in \cite[Section~2.2]{dclt}. Here we need absolute ranks bounded independently of dimension, over fields of arbitrary characteristic.

\begin{lemma}[A bounded absolute defect]\label{lem:bs}
Let
\[
 H=\langle a,z\mid R=za^2z^{-1}a^{-3}=1\rangle,
       \qquad u_0=[zaz^{-1},a].
\]
Every finite-dimensional linear representation of $H$ over a field kills $u_0$. Over every infinite field and for each $m\ge1$ there is an invertible assignment in dimension $m$ satisfying
\begin{equation}\label{eq:bs}
                  d(T_R)\le6,\qquad \nu(T_{u_0})\le11 .
\end{equation}
\end{lemma}

\begin{proof}
In a finite quotient let $n$ be the order of the image of $a$. Conjugacy of its square and cube gives $\gcd(n,2)=\gcd(n,3)$, so both are one. Both powers generate the same cyclic subgroup as $a$, and $z$ normalizes it. Thus $u_0$ dies in every finite quotient. A finitely generated linear group over a field is residually finite by Mal'cev's theorem \cite{malcev68}. Applied to the image of $H$, this proves the first assertion.

\paragraph{Two permutations with weights.}
First take $m=6l$, $l\ge1$. Index a basis by $e_{i,d,k}$, where $i=0,1,2$, $d=0,1$ and $k\in\mathbb Z/l\mathbb Z$. Choose pairwise distinct nonzero $c_0,c_1,c_2\in K$. Define
\begin{align*}
 A e_{i,d,k}&=
 \begin{cases}
 e_{i+1,d,k}& i=0,1,\\
 e_{0,d,k+1}& i=2,
 \end{cases}\\
 B e_{i,0,k}&=c_i e_{i,1,k},\qquad
 B e_{i,1,k}=c_i^{-1}e_{i,0,k+1}.
\end{align*}
Then $B^2=A^3$ shifts $k$ by one. Also $BA-AB$ is invertible. On any given basis vector the two products reach the same position, with distinct coefficients $c_{i+1}$ and $c_i$ for $d=0$, or their reciprocals for $d=1$, with indices modulo three. The positions form a permutation of the basis.

\paragraph{Changing only the ends of cycles.}
The map $A$ has two cycles of length $3l$. In the rescaled basis
\[
       f_{i,0,k}=e_{i,0,k},\qquad f_{i,1,k}=c_i e_{i,1,k},
\]
$B$ has three unweighted cycles of length $2l$. List the $f$'s in order of $i$, then $k=0,\dots,l-1$, then $d$. Replace the three consecutive cycles by two consecutive cycles of length $3l$, obtaining $B'$. There is a $Z$ with $B'=ZAZ^{-1}$, by sending the two $A$-cycles in the $e$-basis to the two new cycles in the $f$-basis, in order.

Only the columns in positions $2l,3l,4l,6l$ can have changed, numbering from one. Each difference is supported on the four positions $1,2l+1,3l+1,4l+1$ and has coordinate sum zero in the $f$-basis. The sum functional is nonzero even in characteristic two. Thus $\rk(B'-B)\le3$. It follows that
\[
 \rk((B')^2-A^3)\le6,\qquad
 \rk(B'A-AB')\ge 6l-6 .
\]
For the first inequality expand $(B')^2-B^2=B'(B'-B)+(B'-B)B$. For the second, the commutation difference changes by rank at most six. Sending $a,z$ to $A,Z$ gives the required bounds in dimension $6l$, since
\[
 T_R-I=((B')^2-A^3)A^{-3},\qquad
 T_{u_0}-I=(B'A-AB')(B')^{-1}A^{-1}.
\]
For $m=6l+s$ with $0\le s<6$ adjoin $s$ trivial coordinates. They add zero to the relator defect and $s$ to the marked nullity. If $l=0$, use the trivial assignment throughout.
\end{proof}

\begin{theorem}[Preservation of the exact spectrum with unit error]\label{thm:completion}
Given a positive integer $k$, a finite presentation $G$ and a nonempty finite list of marks $\mathbf w$, one can effectively construct a simple rank-three matroid $D^+$ such that, simultaneously over all infinite fields,
\[
      A_m(D^+)=
        \begin{cases}
          0& m\in\Sigma_K(G,\mathbf w),\\
          1& m\notin\Sigma_K(G,\mathbf w).
        \end{cases}
\]
In every dimension the matroid admits $k$ witnesses satisfying \eqref{eq:disjoint}. In particular, for each $k$ there is a fixed simple rank-three matroid $W_k$ with these witnesses and $A_m(W_k)=1$ for every $m$ over every infinite field.
\end{theorem}
\begin{proof}
Form the free product $G*H$ with disjoint generators and replace each $w_i$ by $w_i u_0$. In every representation the new factor kills $u_0$. Conversely any representation of $G$ extends by taking $H$ trivial. Thus the marked spectrum is unchanged.

For an approximate assignment do the reverse. Give $G$ the trivial assignment and use Lemma~\ref{lem:bs} on $H$. All new marks then have the same matrix and \eqref{eq:capacity} holds with $L=11$. Apply Proposition~\ref{prop:disc} with this $L$ and the prescribed $k$. Integrality gives the stated values. For $W_k$ take $G$ trivial with one identity mark. Its marked spectrum is empty since the identity fixes every vector.
\end{proof}

The choice of $k$ precedes construction of the matroid. For $W_k$ each of the $k$ witnesses errs somewhere, yet no subset sees an error from two of them. A single witness may err on several different lines. Figure~\ref{fig:fan} illustrates the placement for one cap. This is the property we will use for budgets below one.

\section{The undecidable gap}\label{sec:gap}

Given a finitely presented $G$ and word $w$, it is undecidable whether some finite quotient separates $w$ from the identity \cite{slobodskoi68}. One can even fix $G$ \cite[Theorem~2.1]{bw}. We combine \cite[Lemma~5.1 and Theorem~5.2]{period} with the unit bound of Theorem~\ref{thm:completion}.

\begin{lemma}\label{lem:dichotomy}
From $(G,w)$ one can effectively construct a simple rank-three matroid $M$ with $A_m(M)\le1$ for every $m$ and the following alternatives over every infinite field.
\begin{enumerate}[label=\textup{(\alph*)}]
\item If there is a separating quotient of order $q$, then every $m\ge q$ is exact.
\item If there is no separating quotient, then no dimension is exact.
\end{enumerate}
A second construction ensures that every even dimension is always exact, preserves \textup{(a)} and replaces \textup{(b)} by the exclusion of all odd dimensions.
\end{lemma}
\begin{proof}
Adjoin free generators $y,z_1,z_2$ and mark
\[
                    c=[w,z_1][ywy^{-1},z_2].
\]
In the absence of a separating quotient, Mal'cev's theorem applied to the image of $G$ gives $w=I$ and hence $c=I$ in every linear representation.

Given a separating quotient of order $q$, write $m=kq+s$ with $k\ge1$ and $0\le s<q$. Represent $G$ by $k$ copies of the regular permutation representation of the quotient together with $s$ trivial coordinates. The permutation $\pi$ of $w$ moves all regular indices. Let $y$ swap the $s$ fixed indices with $s$ distinct moved ones. Then $\pi$ and the conjugate permutation $\sigma$ have no common fixed index. For $z_1,z_2$ use diagonal matrices with independent nonzero entries $\alpha_i,\beta_i$. The diagonal entries of $c$ are
\[
         \frac{\alpha_{\pi^{-1}(i)}}{\alpha_i}
         \frac{\beta_{\sigma^{-1}(i)}}{\beta_i}.
\]
Each is a nonconstant Laurent monomial, so over an infinite field one can make every entry different from one simultaneously. Apply Theorem~\ref{thm:completion} with one witness to obtain the first matroid.

For the second version adjoin a free factor
$\langle g,x\mid xgx^{-1}=g^{-1},\ x^2=1\rangle$ and use the single mark $g^2c$. Taking $g=x=I$ preserves (a). In dimension two let $g$ have diagonal $(\lambda,\lambda^{-1})$ with $\lambda\ne0$ and $\lambda^2\ne1$, let $x$ exchange the two coordinates and take the earlier generators trivial. Direct sums give all even dimensions. If there is no separating quotient the mark condition is invertibility of $g^2-I$. Over an algebraic closure inversion pairs the eigenvalues with equal multiplicities by the conjugacy relation. There are no self-inverse eigenvalues, even in characteristic two, so the dimension is even. Theorem~\ref{thm:completion} now gives the second matroid.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Take the first matroid $M$ in Lemma~\ref{lem:dichotomy} for an arbitrary infinite menu and the second for the strengthened odd-menu assertion. Compute $D$ from the proper flats and bases of $M$ as in Section~\ref{sec:binomial}. With $k=k(j,b)$, let $u$ be the least positive integer satisfying
\[
            u\ge2bD,\qquad \frac{u}{2D^2}>3a+k .
\]
Use $W_k$ of Theorem~\ref{thm:completion} and output
\[
                 N=W_k\oplus M^{\oplus u},\qquad C_N=u+1 .
\]
The rank table is effectively computable. Although $u$ is polynomially bounded in the size of the ground set of $M$ by \eqref{eq:flatcount}, the output table itself can be much larger. An exact representation on $N$ would restrict to an exact one on $W_k$ in the span of its labels, which is impossible. Direct sums of witnesses of unit excess or less give the bound $C_N$ at every resolution. The second construction makes $M$ exact at dimension two, giving $A_2(N)=1$.

\paragraph{Bounded cost.}
If $w$ survives, the menu meets the cofinite spectrum of $M$. Fix any such $m$. For $1\le q\le k$, let $H_q$ be the direct sum of the $q$th witness on $W_k$ at $m$ and exact witnesses on all $M$ summands. Thus
\[
                   \sum_{q=1}^k e_{H_q}(X)\le1
                          \qquad(X\subseteq E(N)).
\]
At length $t$ take the $k$ witnesses $H_q^{\oplus t}$, using the same index in every copy. If $b\ge1$, the sole witness answers every row with excess at most $t$. For $0<b<1$ and any test word with rows $X_i$, direct-sum additivity gives
\begin{equation}\label{eq:rowsum}
         \sum_{q=1}^k\sum_{i=1}^j e_{H_q^{\oplus t}}(X_i)
                   \le jt\le kbt .
\end{equation}
If every witness failed, each would have a row with excess \emph{strictly} greater than $bt$, contradicting \eqref{eq:rowsum}. The failing rows may differ. This proves the integral bound with a single resolution, including equality $kb=j$.

\paragraph{Exponential cost.}
If $w$ does not survive, no allowed dimension is exact for $M$. Corollary~\ref{cor:amplification} gives
\[
             W_c(t,b)\ge W_v(t,b)\ge
             \exp\!\left(\frac{ut}{2D^2}\right)>k\exp(3at)
\]
because $kt>\log k$ for $t\ge1$. The output depends on neither a separating quotient nor a search through the menu. A decision procedure on the promised inputs would decide the finite-group problem.
\end{proof}

\begin{example}[Two rows and half a dimension per copy]
Here $k=4$. At length three a failing row has excess at least two, since $bt=3/2$. Failure of all four witnesses would use at least eight dimensions of excess in total. The left side of \eqref{eq:rowsum} is at most six. Thus at least one of the four witnesses answers both rows.
\end{example}

\begin{proof}[Proof of Corollary~\ref{cor:main}]
The promise implies zero distance. Theorem~\ref{thm:rates} gives finiteness of the rates, the integral versions and the finite approximations. In the first case of the reduction both rates are zero since $1\le W_v(t,b)\le W_c(t,b)\le k$. In the second they are at least $u/(2D^2)>3a$. An approximation within $a$ would give a value at most $a$ in the first case and strictly above $2a$ in the second, deciding the same problem.

Finally suppose an algorithm for the fixed field $K$ could return a nonempty finite subset of the allowed menu approximating either rate within $a$. Apply it to the constructed $N$. If $w$ survives, the returned set must contain a dimension exact for $M$. Otherwise Corollary~\ref{cor:amplification} on that finite set gives a rate above $3a$ instead of at most $a$. If $w$ does not survive, no such dimension is present.

We can distinguish these alternatives without deciding representability over $K$ itself. For each returned $m$ test exactness of $M$ over an algebraically closed field of the fixed characteristic of $K$. Use $m$ columns per element in $m\rho_M(E(M))$ rows and prescribe the ranks on all subsets by vanishing and nonvanishing of minors. These are polynomial conditions with integer coefficients. Quantifier elimination for algebraically closed fields of a fixed characteristic decides the test \cite{sturm41}. A representation over $K$ remains one over its algebraic closure. In the negative case Lemma~\ref{lem:dichotomy} rules out the tested dimensions over \emph{every} infinite field, including that closure. Thus the test on $M$ decides the finite-group problem. Testing $N$ would give the same negative answer in both cases.
\end{proof}

\subsection{Exact selection at rank six}

There is a related finite selection problem at just one copy. For a matroid $N$, call a finite subset $\mathcal F$ of the menu \emph{dominating} if for each allowed $m$ some $m'\in\mathcal F$ satisfies
\[
 \text{for every witness }h\text{ at }m
 \text{ there exists a witness }h'\text{ at }m'
 \text{ with }e_{h'}(X)\le e_h(X)\quad(X\subseteq E(N)).
\]
Here $m'$ must work for all witnesses at $m$. This requirement is different from approximating an asymptotic rate with arbitrary mixing across copies.

\begin{corollary}\label{cor:exactmenu}
A finite dominating subset always exists. Over any fixed infinite field with the odd resolutions there is no algorithm to find one, even for simple rank-six matroids $N$ satisfying
\[
              A_2(N)=1,\qquad 1\le A_m(N)\le2\quad(m\ge1).
\]
There is no computable upper bound in $|E(N)|$ on the least possible largest member. Over $\mathbb C$ both failures persist if a rational resolution-two witness of excess at most one is supplied.
\end{corollary}
\begin{proof}
In a polynomial ring with a variable for each subset $X$, let $I_m$ be the ideal generated by all monomials $\prod_X x_X^{e_h(X)}$ for witnesses at $m$. The displayed dominance condition is precisely $I_m\subseteq I_{m'}$, by monomial divisibility. Every $I_m$ is contained in a maximal member of this family by the ascending chain condition. The distinct maximal members form an antichain, finite by Maclagan's theorem \cite{maclagan80}. Choose one allowed index for each.

For the negative assertions take $N=W_1\oplus M$ using the second construction of Lemma~\ref{lem:dichotomy}. This gives the stated rank and excess bounds. If a separating quotient exists, some odd dimension admits a witness exact on the $M$ summand. A dominating set must contain an odd dimension with that property, since all excesses on subsets of $M$ must remain zero. Conversely, when no quotient separates, no odd dimension is exact for $M$. As in the preceding proof, a returned list would decide the problem by testing $M$ over an algebraically closed field of the same characteristic. A computable upper bound would suffice as well, by testing all odd dimensions up to that bound.

Finally a resolution-two witness with excess at most one exists already over $\mathbb Q$, by the same construction. Enumerating rational matrices and testing the rank conditions finds one. This also supplies a witness for the complex case, without deciding whether $w$ survives.
\end{proof}

\section{Scope and reproducibility}

Two different bounds drive the gap. Each nonexact resolution costs at least one unit on some local test, which is enough for the lower bound in Section~\ref{sec:binomial}. To obtain bounded cost for arbitrarily small positive budgets, we need several witnesses whose errors sum to at most one on \emph{each} subset. The latter property is built into $W_k$, which depends on $j$ and $b$ but is independent of the group input and the length. We do not determine whether the covering-rate result holds with a fixed upper bound on the input rank. The fixed-rank conclusion of Corollary~\ref{cor:exactmenu} concerns dominance on one copy.

The source contains a Python program for finite checks. It tests local identities and small instances. The existence of simultaneous generic choices over an infinite field and the undecidability results rely on the proofs above.

\begin{itemize}
\item \emph{Matrix checks.} Over $\mathbb F_5$ and $\mathbb F_7$ the program checks all invertible two-by-two matrices for both factorizations and for closure of the spokes. It checks the cycle changes at $1\le l\le8$ with all six remainders, and examples of the two commutators. For $l=1$ and weights $(1,2,3)$ the triple $(\rk(B'-B),d(T_R),\nu(T_{u_0}))$ equals $(3,4,0)$ and $(3,4,1)$, respectively.
\item \emph{Small characteristics.} Independently, in dimensions $1$ through $77$ over $\mathbb F_4$ and $\mathbb F_9$, the program computes nullities from weighted cycles. A cycle contributes one fixed dimension precisely when the product of its weights is one, since the first coordinate determines all others.
\item \emph{A marked fan.} For a six-edge boundary over $\mathbb F_{65537}$ the program builds three assignments with a common boundary. It checks the side ranks, all pairs and triples of the 15 labels and the distinct positions of the unit errors. The hole remains independent in each case.
\item \emph{Inequalities.} The program checks \eqref{eq:fixed-binomial} for three-entry arrays and functions $\phi(x)=\max(0,c-x)$ with integer $0\le c\le8$. It enumerates row counts for \eqref{eq:rowsum} at eight budgets, $1\le j\le3$ and $1\le t\le6$, including $kb=j$.
\end{itemize}

To extract the program, save the source as \texttt{paper.tex} and run the following commands with Python 3.8 or later and assertions enabled.
\begin{verbatim}
sed -n 's/^%Q14 //p' paper.tex > verify.py
python3 verify.py
\end{verbatim}

\section*{Funding}
This work was supported by the National Natural Science Foundation of
China (grant number 12571003).

\section*{AI use declaration}
During the preparation and revision of this manuscript,
generative AI tools were used to assist with literature searches,
comparisons with related work, the development and refinement
of mathematical proof strategies and arguments, construction
of examples, and revision of the exposition.
The author has independently reviewed and verified the
mathematical statements, proofs, and references, and assumes
full responsibility for the content of the manuscript.


\end{document}